\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=162mm,textheight=245mm,centering,headheight=15pt,headsep=15pt]{geometry}
\usepackage{amsmath,amssymb,array,booktabs,tabularx}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\hypersetup{pdfauthor={Taylor Leach},
  pdftitle={Infinite Bound States, Essential Spectrum, and Optimal-Rate Exponential Decay for Spin-1/2 Molecules in Lean 4}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\code}[1]{\textnormal{\ttfamily #1}}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}
\newcommand{\HH}{\mathcal H}
\newcommand{\DD}{\mathcal D}
\newcommand{\GG}{\mathcal G}
\newcommand{\WW}{\mathcal W}
\newcommand{\Ztot}{Z_{\mathrm{tot}}}
\newcommand{\esssp}{\sigma_{\mathrm{ess}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\crit}{\sqrt{2(E_n-e)}}
\newcommand{\diff}{\,\mathrm d}
\newcommand{\hashline}[1]{\par\nobreak\noindent{\small\ttfamily #1\par}}
\allowdisplaybreaks[2]

\title[Spin-1/2 molecular spectra in Lean 4]{Infinite Bound States, Essential Spectrum,
and Optimal-Rate Exponential Decay for Spin-1/2 Molecules in Lean 4}
\author{Taylor Leach}
\address{Independent Researcher}
\email{tee@bhfmgmt.com}
\urladdr{https://orcid.org/0009-0007-2475-6573}
\thanks{Taylor Leach, Independent Researcher. ORCID 0009-0007-2475-6573.
Contact \texttt{tee@bhfmgmt.com}.}
\date{4 January 2027}

\begin{document}
\begin{abstract}
We formalize three results for a nonrelativistic spin-$1/2$ molecule
with $N=n+1$ electrons in Lean~4. Write $E_n$ for the energy infimum
of the ion at the same fixed nuclei. Below $E_n$ the spectrum consists
of isolated eigenvalues of finite multiplicity. There are infinitely
many distinct such levels if $n<\Ztot$, where $\Ztot$ is the total
nuclear charge. For every $n\geq0$ the essential spectrum is
$[E_n,\infty)$. For every eigenstate of energy $e<E_n$, ground or
excited, both the state and its weak gradient have square-integrable
exponential weights at every real rate $\alpha<\crit$. The weighted
state itself belongs to the fermionic $H^1$ form domain.
\emph{Optimal-rate} names the exact critical Agmon constant $\crit$.
We prove an upper decay bound only. No matching lower bound is proved.
In Hartree units, positive natural nuclear charges cover every element.
Zero entries are allowed if the total is positive. We omit the constant
nuclear-nuclear repulsion. Two specification files
total 112 lines. Lean's kernel and the Rust checker Nanoda accept the
same proof export.
\end{abstract}
\maketitle

\section{One ionization threshold}

The energy required to leave an electron at rest far from the other
particles determines a threshold. Three different questions concern
that number. How many distinct molecular levels lie below it? Which
energies admit approximate eigenvectors that escape weakly? How much
exponential growth can a bound wave absorb while retaining one weak
derivative in $L^2$? In this model all three questions involve the same
$n$-electron variational infimum, even when the ion has no minimizer.

The mathematics is classical. Zhislin's binding and infinitude theory
\cite{zhislin}, the spectral analysis of van Winter \cite{winter} and
Hunziker \cite{hunziker}, and Agmon's weighted estimates \cite{agmon}
supply the context. For operator theory and the quantum mechanics of
matter see also \cite{rs,ls}. Our contribution is a formal derivation in
one spinor model, together with a short statement that can be checked
before reading any of its proof dependencies. The proof sketches below
describe the actual route taken in the formalization.

Two distinctions matter. A strict drop $E_{n+1}<E_n$ supplies a trial
vector below threshold. Infinitely many distinct energies require a
way to leave every finite low spectral space. Likewise, a small
Rayleigh quotient error does not by itself give a small operator
residual. We construct large trial spaces for the first problem and
pass through the dual of the form domain for the second. The resulting
localization inequality also supplies the uniform bound in the decay
argument.

\subsection{Prior formalizations}
The following comparison concerns public GitHub and Lean searches
as of 4 January 2027. It cannot establish worldwide absence or priority.
The dates identify the inspected snapshots. Section~\ref{sec:checks}
describes checks on the present package only.

\medskip
{\small
\noindent\begin{tabularx}{\linewidth}{@{}p{.33\linewidth}Y@{}}
\toprule
Project and pin & Results credited \\
\midrule
\code{hyllios/lean\_dft}\newline
\code{eef1b445}, 3 Jan 2027 \cite{dft} &
Scalar and spinless fermionic molecular HVZ
(\code{hvz}, \code{fermionic\_hvz}), single-drop
\code{zhislin} and \code{fermionic\_zhislin}, a min-max dichotomy,
and molecular Kato on Schwartz space with $H^2$ domain.\\
\addlinespace
\code{exact-orbitals/}\newline\code{ks-molecules}\newline
\code{9608f74e}, 4 Jan 2027 \cite{ks} &
Spin-$1/2$ strict binding (\code{groundEnergy\_strictBinding}),
ground-state $L^2$ exponential decay for some $b>0$
(\code{ground\_states\_decay}) and the electron-count bound
\code{exists\_bounded\_attained\_count}.\\
\addlinespace
\code{scottnarmstrong/}\newline\code{LiebThirring}\newline
\code{8bf4656f}, 7 Oct 2026 \cite{lt} &
Stability of matter, Thomas--Fermi theory and Lieb's 1984
atomic excess-charge theorem $N<2Z+1$, with Nanoda verification.\\
\addlinespace
\code{whiteteebhf/forbidden-}\newline
\code{fifteenth-electron}\newline\code{v2.0.0} \cite{companion} &
The 41 certified unit-charge three-dimensional Coulomb modules reused
here without changes, totaling 5,032 lines.\\
\bottomrule
\end{tabularx}\par}
\medskip

The comparison is sensitive to the quantifiers. A min-max dichotomy
may allow a finite list of levels. An electron-count bound varies
the number of electrons, whereas infinitude here counts energies at
a fixed number. A positive rate for ground states leaves open the
range of rates and the estimate for excited states. Our charges are
integral. This restriction matters when comparing with results allowing
arbitrary positive real charges.

\section{Model and mathematical specification}\label{sec:model}

\subsection{Fixed sites and the spinor space}
Fix $K\in\NN$, positions $R_k\in\RR^3$ and charges
$Z_k\in\NN$ with $\Ztot=\sum_k Z_k>0$. Here $\NN$ contains zero.
The positive natural charges cover every chemical element. Zero entries
make no contribution. The positions may coincide. We work in Hartree
units, with no magnetic field, no relativistic terms and no nuclear
kinetic energy. We omit the nuclear-nuclear repulsion constant. In
particular, no value for that constant is needed at coincident sites.

For a count $j\geq0$ write $X_j=(\RR^3)^j$ and $S_j=\{0,1\}^j$.
A wave is a member of
\[
   \WW_j=\bigoplus_{s\in S_j}L^2(X_j;\CC),\qquad
   \ip{v}{u}=\sum_s\int_{X_j}\overline{v_s(x)}\,u_s(x)\diff x .
\]
The inner product is linear in its second argument. Set
$M(u)=\ip{u}{u}=\norm{u}^2$. The physical subspace $\HH_j$ consists of
waves satisfying
\begin{equation}\label{eq:fermi}
 u_{s\circ\pi}(x\circ\pi)=\operatorname{sgn}(\pi)u_s(x)
 \quad(\pi\in\mathfrak S_j,\ s\in S_j,\ \text{a.e. }x\in X_j).
\end{equation}
A permutation exchanges the spin labels along with the positions.
For example the two opposite-spin components of a two-electron wave
are related to each other by exchange. Neither component need be
spatially alternating by itself.

For $1\leq i\leq j$ and $1\leq a\leq3$, the assertion that
$g=\partial_{ia}u_s$ means $g\in L^2$ and
\begin{equation}\label{eq:weak}
    \int f g=-\int (\partial_{ia}f)u_s
    \qquad\bigl(f\in C^\infty_c(X_j;\RR)\bigr).
\end{equation}
Real test functions suffice for this complex identity. In Lean the
direction in the Fr\'echet derivative is the $a$th Cartesian unit vector
inserted into slot $i$. All component functions are taken modulo
almost-everywhere equality.

\subsection{Form, domain and energy}
The electronic potential and form are
\begin{align}
 V_j(x)&=\sum_{i<l}\frac1{\abs{x_i-x_l}}
          -\sum_{i,k}\frac{Z_k}{\abs{x_i-R_k}}, \label{eq:potential}\\
 q_j(v,u)&=\tfrac12\sum_{i,a}\ip{\partial_{ia}v}{\partial_{ia}u}
                       +\ip{v}{V_j u}. \label{eq:form}
\end{align}
We use $\abs{\cdot}$ for a Euclidean norm as well as scalar modulus,
and $q_j[u]=\operatorname{Re}q_j(u,u)$. A collision sets a denominator
to zero on a null set. Lean's total inverse fixes a representative there
without changing the integrals. Each electron pair contributes exactly once.

The structure \code{FormDom} packages a wave, a proof of
\eqref{eq:fermi}, a full derivative array satisfying \eqref{eq:weak},
and a field \code{vu} asserting $V_j u_s\in L^2$ for every $s$. Denote
the set of representable waves by $\DD_j$. The separate theorem
\code{DomIff} states, for every such $R,Z$ and every $j$,
\begin{equation}\label{eq:dom}
 u\in\DD_j\quad\Longleftrightarrow\quad
 u\in\HH_j\quad\text{and}\quad
 \partial_{ia}u_s\in L^2(X_j)\quad\text{for every }i,a,s.
\end{equation}
Thus $\DD_j=H^1_{\mathrm{Fermi}}$. The field \code{vu} imposes no additional
condition. For $j>0$ define
\[
 \mathcal V_j=\{q_j[u]:u\in\DD_j,\ M(u)=1\},\qquad
 E_j=\inf\mathcal V_j .
\]
The normalized energy set has the same definition at $j=0$, with
$E_0$ set explicitly to zero. There is one empty spin string and one
empty position tuple. The kinetic and potential sums vanish.

\subsection{The operator is specified by its graph}
Define $\GG_j(u,w)$ by
\begin{equation}\label{eq:graph}
 u\in\DD_j,\qquad w\in\HH_j,\qquad
 q_j(v,u)=\ip{v}{w}\quad(v\in\DD_j).
\end{equation}
Write $H_ju=w$ for this relation and $\operatorname{eig}_j(e,u)$ for
$\GG_j(u,eu)$. The relation allows $u=0$. A discrete level will require
a unit witness. The operator domain consists of waves admitting a $w$
in \eqref{eq:graph}. Equation~\eqref{eq:dom} concerns the form domain.

For $z\in\CC$, \code{invAt} asks for $C\geq0$ such that every
$f\in\HH_j$ has a unique solution of $\GG_j(u,f+zu)$, and this solution
satisfies $M(u)\leq C M(f)$. Write $\sigma_{\RR}(H_j)$ for the real
points where this assertion fails. The predicate \code{sound} contains
the following claims together.
\begin{itemize}
\item $\mathcal V_j$ is nonempty and bounded below, with
      $E_j=\min\sigma_{\RR}(H_j)$.
\item Every nonreal $z$ satisfies \code{invAt}. The graph is single-valued.
\item A pair $(u,w)$ lies in the graph exactly when $u,w\in\HH_j$
      and $\ip{u}{y}=\ip{w}{v}$ for every graph pair $(v,y)$.
\end{itemize}
The last equivalence identifies the graph with its adjoint on the
fermionic space. This gives the self-adjoint interpretation without
building a differential operator into the statement.

\subsection{Essential and discrete spectra}
The specification uses the singular Weyl sequence definition. A real
$\lambda$ belongs to $\esssp(H_j)$ if graph pairs $(u_l,w_l)$ exist with
\begin{equation}\label{eq:weyl}
  M(u_l)\longrightarrow1,\quad
  \ip{v}{u_l}\longrightarrow0\quad(v\in\WW_j),\quad
  M(w_l-\lambda u_l)\longrightarrow0 .
\end{equation}
Even a test $v$ without the symmetry \eqref{eq:fermi} is allowed.
A discrete level is a member of $\sigma_{\RR}(H_j)$ with a normalized
eigenvector, all eigenvectors at that energy in the complex span of
one finite set, and a neighborhood containing no other point of the
real spectrum.

\medskip
{\small
\noindent\begin{tabularx}{\linewidth}{@{}l l Y@{}}
\toprule
Specification & Lines & Contents \\
\midrule
\code{R1Spec.lean} & 1--18 & Six Mathlib imports, spaces, parameters and inner product.\\
 & 19--36 & \code{Fermi}, \code{Weak}, \code{coulombPot} and \code{FormDom}.\\
 & 38--44 & \code{energyForm}, \code{mass}, \code{vals} and \code{bottom}.\\
 & 45--59 & \code{graph}, \code{eig}, \code{invAt}, \code{specR} and \code{sound}.\\
 & 61--70 & \code{ess} and \code{discrete}.\\
 & 72--87 & Both stages, \code{FlagshipFull} and the separate \code{DomIff}.\\
\code{R2bSpec.lean} & 1--9 & Only \code{R1Spec} imported. Euclidean \code{configRadius}.\\
 & 11--25 & \code{AgmonSharpH1} and \code{FlagshipWithAgmon}.\\
\bottomrule
\end{tabularx}\par}
\medskip

These 87 and 25 lines are the entire external statement. They import
no project proof module. In particular, the general symbol \code{Spec}
used by the earlier unit-charge development is absent from their imports.

\section{Main theorems}\label{sec:statements}

In all three statements, $K,n\in\NN$, the $R_k$ are arbitrary, the
$Z_k$ are natural numbers with $\Ztot>0$, and $N=n+1$.
Both electron counts refer to the same sites and charges.

\begin{theorem}[Stage 1, \code{FlagshipStage1}]\label{thm:stage1}
The assertion \code{sound} holds at both $n$ and $N$. We have
$\esssp(H_N)\subseteq[E_n,\infty)$ and every element of
$\sigma_{\RR}(H_N)$ less than $E_n$ is discrete. If $n<\Ztot$, then
\[
 \{e\in\RR:e<E_n,\ e\text{ is a discrete level of }H_N\}
 \quad\text{is infinite},\qquad E_n\in\esssp(H_N).
\]
In addition, the separate domain theorem \code{DomIff} gives
\eqref{eq:dom} at every count.
\end{theorem}

The infinitude assertion counts distinct real numbers. For every fixed
$t<E_n$ only finitely many spectral points lie below $t$. Consequently
every injective sequence of the stated levels converges to $E_n$.
The proof uses this consequence internally to obtain threshold membership.

\begin{theorem}[Stage 2, \code{FlagshipStage2}]\label{thm:stage2}
For every $n\geq0$,
\begin{equation}\label{eq:hvz}
                   \esssp(H_{n+1})=[E_n,\infty).
\end{equation}
\end{theorem}

The conjunction \code{FlagshipFull} retains all of Stage~1.
In particular the condition $n<\Ztot$ enters the infinitude argument.
It is unnecessary in \eqref{eq:hvz}. The assertion concerns the set of
essential spectral values. It makes no classification by spectral type
inside that set.

\begin{theorem}[R2b-Sharp, \code{AgmonSharpH1}]\label{thm:agmon}
Let $\GG_N(u,eu)$ with $e\in\RR$ and $e<E_n$. Define
\[
  \rho(x)=\left(\sum_{i=1}^N\abs{x_i}^2\right)^{1/2},
  \qquad \alpha_c(e)=\crit .
\]
For every real $\alpha<\alpha_c(e)$ there exists a form representative
$v$ with $v_s(x)=\exp(\alpha\rho(x))u_s(x)$ almost everywhere for every
spin string. Moreover, for every form representative of $u$, each
of its weak derivatives $d_{ia,s}$ satisfies
\[
              \exp(\alpha\rho)\,d_{ia,s}\in L^2(X_N).
\]
\end{theorem}

Here $\rho$ is the Euclidean norm in all $3N$ coordinates. For two
particles at distance one from the origin it is $\sqrt2$, whereas
the maximum of the two distances is one. A maximum radius will be useful
for separating supports, but the two radii play different roles.
The theorem uses no ground-state or positivity hypothesis on $u$.

For example, at any $0<\alpha<\alpha_c(e)$ the conclusions immediately
give the integrated tail estimate
\begin{equation}\label{eq:tail}
 \sum_s\int_{\rho>L}\left(\abs{u_s}^2+\sum_{i,a}\abs{d_{ia,s}}^2\right)
         \diff x \ \leq\ C_\alpha\exp(-2\alpha L) .
\end{equation}
Indeed, multiply the integrand by $\exp(2\alpha\rho)$ and bound the
inverse weight on the indicated region. Equation~\eqref{eq:tail} follows
from the two exported norm conclusions. No pointwise estimate, lower
decay bound or assertion at $\alpha_c(e)$ follows from the stated proof.

\begin{remark}[Two checks on the quantifiers]
For one electron $E_0=0$, so inserting $e=-1/2$ gives the open range
$\alpha<1$. This substitution checks the units without presupposing a
particular hydrogen eigenfunction. For charges $(8,1,1)$ at any sites,
$N=10$ satisfies the infinitude condition and has threshold $E_9$.
At $N=11$ the threshold becomes $E_{10}$ and the decay result applies
to any state below it. These statements do not establish existence of
a bound state of that negative ion.
\end{remark}

The exported theorem \code{flagship\_with\_agmon} proves
\code{FlagshipWithAgmon}, the conjunction of \code{FlagshipFull} and
\code{AgmonSharpH1}. The second root,
\code{flagship\_with\_agmon\_dom\_iff}, proves \code{R1Spec.DomIff}.
A reader checking the form-domain interpretation should inspect both.

\section{From unit charges to a compact localization bound}\label{sec:local}

\subsection{Transport and the shifted space}
Put $m=\Ztot$. The map \code{finSigmaFinEquiv} identifies
$\coprod_{k<K}\mathrm{Fin}(Z_k)$ with $\mathrm{Fin}(m)$. Assign to
every copy of site $k$ the position $R_k$. The resulting list of $m$
unit sites has exactly the same electronic potential as
\eqref{eq:potential}, pointwise, since the $k$th summand occurs $Z_k$
times. The module \code{R1Bridge} transports form data in both directions
and proves equality of forms and bottoms, then equivalence of graphs,
bounded inverses and spectral predicates. This explains both the
integer-charge hypothesis and the absence of a separation hypothesis
on the sites.

The unit-charge development \cite{companion} treats nuclear and pair
singularities using three-dimensional Hardy estimates in the relevant
displacement variables. Smooth approximation and closedness of weak
derivatives carry these bounds to $H^1$. A finite sum gives $V_ju_s\in
L^2$, proving the nontrivial implication in \eqref{eq:dom}. Antisymmetric
smooth compactly supported waves are a form core. In particular, a
bound established first on that core extends whenever both sides are
continuous in the form norm.

The estimate used for coercivity is
\begin{equation}\label{eq:coercive}
   q_j[u]\ \geq\ \tfrac14\norm{\nabla u}^2-jm^2\norm{u}^2 .
\end{equation}
With $c_j=1+jm^2$, let $\ip{v}{u}_{\DD_j}=q_j(v,u)+c_j\ip{v}{u}$.
The resulting Hilbert norm controls the physical norm. Write
$J_j:\DD_j\to\WW_j$ for inclusion. Against a fermionic input $f$,
$J_j^*f$ solves the shifted equation, since
\[
    q_j(v,J_j^*f)+c_j\ip{v}{J_j^*f}=\ip{v}{f}.
\]
Here and below a form vector in a physical inner product means its
underlying wave. Surjectivity of the shifted graph and symmetry give the
adjoint equivalence in \code{sound}. For example an adjoint pair $(u,w)$
must have the same first component as the shifted solution for
$f=w+c_ju$, by testing their difference against the shifted range.

The bounded form-space operator $I-(z+c_j)J_j^*J_j$ represents
$q_j(v,u)-z\ip{v}{u}$. The modules \code{Resolvent} and
\code{SpectralBottom} use this operator to exclude nonreal and real
sub-bottom spectral points. If a bounded inverse existed at $E_j$,
testing the nonnegative excess form on a unit trial minus a small
multiple of its inverse image would give a uniform positive gap above
$E_j$ for every unit trial. This contradicts the infimum. This proves
the spectral-minimum assertion of \code{sound}.

\subsection{Iteration of the exterior barrier}
Write $q=q_N$, $c=c_N$ and $P_Bu=\mathbf 1_B u$ for restriction to a
compact configuration set $B$. Local compactness here means compactness
of $P_B:\DD_N\to\WW_N$. The earlier modules prove it by translation
estimates and finite observations on balls, summed over the finite spin
set. The cutoff set need not respect permutations.

\begin{lemma}[\code{R1Keystone}]\label{lem:loc}
For every $b<E_n$ there are compact $B\subset X_N$ and $A\geq0$ with
\begin{equation}\label{eq:loc}
           q[u]\geq b\norm{u}^2-A\norm{P_Bu}^2
           \qquad (u\in\DD_N).
\end{equation}
\end{lemma}

\begin{proof}[Proof sketch]
For $b\leq E_N$ take $A=0$. Otherwise fix $\delta>0$ with
$b+2\delta\leq E_n$ and set $p_b(u)=q[u]-bM(u)$. The exterior barrier
has a smooth inner multiplier $W$, a compact set $B$ and a loss constant
$L>0$. Where the exterior window in a marked coordinate is active, the
nuclear attraction in that coordinate is at most $\delta$. Freezing
its spin and position leaves an alternating $n$-electron slice.
The remaining energy is at least $E_n$ times its mass. The repulsions
of the marked electron have the favorable sign. Integrating the
resulting nonnegative exterior contributions gives the step
\[
 p_b(Wu)+\tfrac L2 M(u)
       \leq p_b(u)+L\norm{P_Bu}^2
\]
for smooth alternating $u$. Both global and local mass contract under
$W$. For $v=W^J u$, summing the $J$ inequalities therefore yields
\[
 p_b(v)+\tfrac{JL}{2}M(v)
       \leq p_b(u)+JL\norm{P_Bu}^2 .
\]
Take $J=\lceil 2(b-E_N)/L\rceil$. The left side is nonnegative by the
variational lower bound, and $JL\leq2(b-E_N)+L$. Density extends the
estimate with $A=JL$ to $\DD_N$. For $n=0$ the slice has energy zero,
as prescribed by the vacuum convention.
\end{proof}

The iteration allows $b$ to approach the ion threshold from below.
A bound at just one energy near $E_N$ would be insufficient for the
decay rates or the discreteness assertion arbitrarily close to $E_n$.

\section{Stage 1. Discreteness and Zhislin infinitude}\label{sec:s1}

\subsection{Extracting eigenvectors on complements}
Fix a finite span $S$ of eigenvectors in the form space and put
$M_S=S^{\perp_{\DD_N}}$. For an eigenvector $a$ at $\lambda$,
\[
   \ip{a}{v}_{\DD_N}=(\lambda+c)\ip{a}{v}.
\]
The factor is positive for nonzero $a$. The orthogonality conditions
to this span consequently coincide in the two inner products
(\code{R1Complement}). Suppose $u\in M_S$ has $q[u]<t\norm{u}^2$
with $t\leq E_n$. Choose $b<t$ strictly above its Rayleigh quotient.
For $T=J_N|_{M_S}$, Lemma~\ref{lem:loc} gives
\begin{equation}\label{eq:attain}
 \norm{Tv}^2\leq\frac{\norm{v}_{\DD_N}^2}{b+c}
          +\frac{A}{b+c}\norm{P_B v}^2,\qquad
 \norm{T}^2>\frac1{b+c}.
\end{equation}
The trial implies $b>E_N$, so the denominator is positive. The compact
error term and strict inequality let \code{Attainment.compact\_error}
produce a unit form vector at which $\norm{T}$ is attained. Its extremal
equation gives an eigenvalue $\norm{T}^{-2}-c<b$ on the complement.
Mixed terms with $S$ vanish, hence the equation holds for every form
test. Normalization in the physical norm finishes \code{R1Extraction}.

\subsection{Finite lists and the inverse}
Fix $t<E_n$. Either finitely many eigenvectors below $t$ leave a
complement on which $q\geq tM$, or the extraction step constructs an
infinite orthonormal sequence $(a_l)$ with energies below $t$.
The latter sequence is bounded in the form norm. Choose $t<b<E_n$.
For $l\ne h$, orthogonality gives $M(a_l-a_h)=2$ and
$q[a_l-a_h]<2t$. Thus \eqref{eq:loc} forces
\[
           A\norm{P_B a_l-P_B a_h}^2\geq2(b-t)>0 ,
\]
contradicting compactness. This finite-list argument in \code{R1Finite}
also places each lower eigenspace in a finite span.

For a real $r<t$ different from all energies in the list, invert
$I-(r+c)J_N^*J_N$ on each listed eigenvector by multiplication by
$(\lambda+c)/(\lambda-r)$. On the invariant complement the estimate
\[
  \norm{v}_{\DD_N}^2
   \leq \left(1+\frac{\abs{r+c}}{t-r}\right)
                 \abs{q[v]-rM(v)}
\]
gives a closed range with zero orthogonal complement. This yields
the bounded inverse in the graph definition (\code{R1Inverse}).
Consequently the list contains every spectral point below $t$.
Taking a larger strict cutoff than the point under consideration
gives isolation in the whole real spectrum (\code{R1Discrete}).

For a singular sequence at $e$, \eqref{eq:graph} and
\eqref{eq:weyl} imply $q[u_l]\to e$, so the sequence is form bounded.
Compact restriction and physical weak convergence imply
$\norm{P_Bu_l}\to0$. Passing to the limit in \eqref{eq:loc} yields
$e\geq b$ for every $b<E_n$. This proves the essential-spectrum
inclusion in Theorem~\ref{thm:stage1} (\code{R1Essential}).

\subsection{A localized ion without a decay assumption}
For $n<m$ we construct arbitrarily distant trials below $E_n$.
The inductive property \code{Ready} for a count $j$ asserts that,
for all sufficiently large $R$, a normalized smooth alternating ion
trial $\phi_R$ exists with
\[
 \max_i\abs{x_i}\leq2R\quad\text{on its support},\qquad
 q_j[\phi_R]-E_j\leq C/R^2 .
\]
The vacuum starts the induction. Given a strict drop $E_j<E_{j-1}$
for $j>0$, choose $E_j<b<E_{j-1}$ in the localization lemma for this
ion. A fresh smooth unit trial with excess below $R^{-2}$ retains a
uniform positive mass on the associated compact set for large $R$.

The modules \code{R1Cutoff}, \code{R1IMS} and \code{R1Ion} use
a smooth permutation-invariant angle $\theta_R$, equal to $\pi/2$
on that compact set and zero outside the cutoff. Splitting the trial
into $\sin(\theta_R)\phi$ and $\cos(\theta_R)\phi$ cancels the mixed
derivatives. The sum of their energies differs from $q_j[\phi]$ by
$\tfrac12\int\abs{\nabla\theta_R}^2\abs{\phi}^2$, summed over spin,
of order $R^{-2}$. The discarded part has nonnegative excess form
$q_j-E_jM$. Renormalizing the retained part proves \code{Ready}.
Only a smooth near-minimizer was needed at each scale.

\subsection{The charge surplus and trial spaces}
Given \code{Ready} at $n<m$, set $r=4(m+n+1)R$. Place a packet in
$r<\abs{z}<2r$. For $s=\abs{z}$, the ion and all nuclei are within
$2R$ of the origin for large $R$. The interaction of the packet
electron satisfies
\begin{equation}\label{eq:gain}
 \sum_i\frac1{\abs{z-x_i}}-\sum_k\frac{Z_k}{\abs{z-R_k}}
 \leq \frac{n}{s-2R}-\frac{m}{s+2R}
 \leq-\frac{m-n}{4r}.
\end{equation}
For the last step use $(m+n)2R\leq(m-n)s/2$, which follows from
$m-n\geq1$ and the chosen scale. The scaled packet costs at most
$D/r^2$ per unit mass. For large $R$,
\[
        C/R^2+D/r^2 < (m-n)/(4r) .
\]
The product therefore has negative excess at $E_n$. Antisymmetrizing
over the possible slots of the distant electron preserves this sign,
because the slots have disjoint supports. Normalization produces a
trial below $E_n$ and gives the strict drop needed in the induction
(\code{R1Attraction}, \code{R1Attachment}, \code{R1Binding}).

Choose successive shell radii with $r_{l+1}>3r_l$. The largest particle
radius selects the shell. Even the closed support bands are disjoint,
and the derivative supports stay in those bands. Hence both mass
and form are diagonal on the resulting family (\code{R1Disjoint}).
For any $d$, the first $d+1$ trials span a space on which $q-E_nM$
is strictly negative away from zero. Projection onto any $d$-dimensional
span has a nonzero kernel there (\code{R1TrialSpan}).

Finally, given $t<E_n$ choose $t<b<E_n$ and take a finite list leaving
the lower bound $bM$ on its complement. The preceding argument gives
a trial there below $E_n$. Extraction gives a discrete energy in
$[b,E_n)$. Thus there is a higher level above every strict cutoff.
Finiteness below each cutoff forces accumulation at $E_n$. Unit
eigenvectors at distinct levels are orthogonal, hence weakly null.
Their residual norms at $E_n$ equal their energy gaps. This gives
\eqref{eq:weyl} at $E_n$ and completes the proof sketch of
Theorem~\ref{thm:stage1} (\code{R1Infinite}, \code{R1Stage1}).

\section{Stage 2. From a remote packet to a graph sequence}\label{sec:s2}

We prove the reverse inclusion in Theorem~\ref{thm:stage2}. Fix
$\lambda\geq E_n$ and choose $k\in\RR^3$ with
$p=\abs{k}^2/2=\lambda-E_n$. The construction includes $k=0$.
For every $\varepsilon>0$ and escape radius $T$, we seek a unit form
vector $a$ supported where $\max_i\abs{x_i}>T$ and satisfying
\begin{equation}\label{eq:res}
 \abs{q_N(v,a)-\lambda\ip{v}{a}}
       \leq C(m,n)\varepsilon\norm{v}_{\DD_N}
       \qquad(v\in\DD_N).
\end{equation}
The error is uniform in the support radius of the ion trial.

\subsection{An ion and a complex packet}
Choose a smooth, compactly supported, alternating unit trial $\phi$
for the ion, with $q_n[\phi]-E_n\leq\varepsilon^2$. For a compactly
supported smooth envelope $h$ in three dimensions, the phase calculation
in \code{R1WeylCalculus} and \code{R1WeylPhase} gives
\[
 (-\tfrac12\Delta-p)(\exp(ik\cdot z)h)
 =\exp(ik\cdot z)(-\tfrac12\Delta h-i k\cdot\nabla h).
\]
Dilate a fixed bump at inverse scale $3/L$, translate its center to
$z_0$, normalize it and apply the phase. The resulting $g$ has unit
$L^2$ norm, support inside $B(z_0,L)$ and
\[
  \norm{(-\tfrac12\Delta-p)g}_2
     \leq C_2/L^2+C_1\abs{k}/L .
\]
Indeed the squared gradient and Laplacian norms of the normalized
envelope scale as $L^{-2}$ and $L^{-4}$, respectively
(\code{R1WeylScale}, \code{R1WeylPacket}). First make this error at
most $\varepsilon$. Then choose the center beyond $T$ and far enough
from the ion support and nuclei that every relevant distance is at
least $D=(m+n)/\varepsilon$. The absolute interaction is at most
$(m+n)/D=\varepsilon$. This argument uses no charge surplus.

Give the extra electron the same amplitude in both spin channels,
initially in one marked slot. Antisymmetrize $g(z)\phi(y)$ by the
signed sum over $n+1$ possible marked slots. They have disjoint
supports because the marked electron is remote. Each product has mass
two, so the normalizing factor is $1/\sqrt{2(n+1)}$. Against an
alternating test all signed slot pairings agree by simultaneous
permutation invariance. These are the two distinct uses of symmetry in
\code{R1WeylAttach} and \code{R1WeylSlots}.

\subsection{Why a near-minimizer suffices}
For smooth tests, integration by parts identifies the classical
Schr\"odinger pairing with the form defect (\code{R1WeylPair},
\code{R1WeylForm}). The product rule leaves three terms. They are the
ion defect times $g$, the free packet defect times $\phi$, and the
interaction times $g\phi$ (\code{R1WeylProduct}). The first term is
delicate because no $L^2$ bound on $(H_n-E_n)\phi$ was assumed.

Set $d_n(w,\phi)=q_n(w,\phi)-E_n\ip{w}{\phi}$. Positivity of $d_n$
and Cauchy--Schwarz give
\begin{equation}\label{eq:ioncs}
 \abs{d_n(w,\phi)}^2
 \leq d_n(w,w)d_n(\phi,\phi)
 \leq \varepsilon^2\norm{w}_{\DD_n}^2 ,
\end{equation}
where diagonal values are real. The last inequality uses $E_n+c_n>0$.
It also holds at $n=0$. Freeze the marked position $z$ and spin
$\tau$ of a smooth alternating test $v$. Its spectator slice
$v_{\tau,z}$ is an admissible $n$-electron test. With $S_{\tau,z}$
the sum of its squared $L^2$ norm and squared gradient norm in the
remaining variables, the squared modulus of the one-slice pairing
is bounded by
\[
  \left(2\abs{(-\tfrac12\Delta-p)g(z)}^2+
        2C_0(m,n)^2\varepsilon^2\abs{g(z)}^2\right)S_{\tau,z}.
\]
This follows from \eqref{eq:ioncs}, the upper form-norm bound and the
remote field estimate. Sum over $\tau$ and integrate in $z$. The
first factor has integral of order $\varepsilon^2$ and Fubini bounds
the integral of $S_{\tau,z}$ by $4\norm{v}_{\DD_N}^2$. Cauchy--Schwarz,
the slot factor and normalization yield \eqref{eq:res}. Density extends
it to all tests. The chain runs through \code{R1WeylCauchy},
\code{R1WeylIntegral}, \code{R1WeylFubini}, \code{R1WeylField},
\code{R1WeylSlice} and \code{R1WeylResidual}.

\subsection{Passage to the graph}
Choose $T=l$, $\varepsilon_l=1/(l+1)$ and the corresponding $a_l$.
Against any fixed $v\in\WW_N$, the absolute pairing is bounded by the
$L^2$ norm of the tail of $v$ outside $\max_i\abs{x_i}\leq l$.
This tends to zero (\code{R1WeylEscape}). To obtain actual graph
vectors, put $b_l=(\lambda+c)J_N^* a_l$. Then
\begin{align*}
 \ip{v}{a_l-b_l}_{\DD_N}&=q_N(v,a_l)-\lambda\ip{v}{a_l},\\
 (H_N-\lambda)b_l&=(\lambda+c)(a_l-b_l).
\end{align*}
Testing the first line with $v=a_l-b_l$ gives
$\norm{a_l-b_l}_{\DD_N}\leq C(m,n)\varepsilon_l$. It follows that
the $b_l$ have masses tending to one and the same weak limit as $a_l$.
The second line gives the required strong residual. This is
\code{R1GraphLift}. It avoids dividing by $\lambda+c$ or by a vector
norm. The modules \code{R1WeylSequence} and \code{R1Stage2} conclude
\eqref{eq:hvz} by combining the two inclusions.

\section{R2b-Sharp. Exponential decay in the form domain}\label{sec:decay}

\subsection{Admissible weights and the identity}
Let $H_Nu=eu$ and $e<E_n$. For $0\leq\alpha<\crit$, positive $R$ and
$0<\varepsilon\leq1$, set
\begin{equation}\label{eq:saturation}
 r_\varepsilon=(\varepsilon^2+\rho^2)^{1/2},\qquad
 F=F_{R,\varepsilon}=\frac{\alpha Rr_\varepsilon}{R+r_\varepsilon}.
\end{equation}
The regularization at the origin and saturation at infinity serve
different purposes. The first gives smoothness and the second bounds
$F$ above by $\alpha R$. Both preserve permutation invariance.
Differentiation in the $3N$ Cartesian directions gives
\begin{equation}\label{eq:phasegrad}
 \partial_{ia}F=\alpha
       \left(\frac{R}{R+r_\varepsilon}\right)^2
       \frac{x_{ia}}{r_\varepsilon},\qquad
 \sum_{i,a}\abs{\partial_{ia}F}^2\leq\alpha^2 .
\end{equation}
Summing the squares before estimating avoids a dimension factor.
These are the calculations in \code{R2bRadius} and \code{R2bWeight}.

Put $w=\exp(F)u$. Testing \eqref{eq:weak} with a smooth multiplier
times a compactly supported test proves
$\partial_{ia}w=\exp(F)(\partial_{ia}u+(\partial_{ia}F)u)$.
For fixed $R,\varepsilon$, both $\exp(F)$ and its first derivatives
are bounded. The same holds with $2F$. This makes $w$ and
$\exp(2F)u$ valid form vectors (\code{R2bMultiplier}).
In the form equation take the test $\exp(2F)u$, take real parts and
subtract from $q_N[w]$. The potential terms agree and the kinetic
cross terms cancel, leaving the identity of \code{R2bIdentity},
\begin{equation}\label{eq:agmon}
 q_N[w]-e\norm{w}^2
   =\tfrac12\sum_s\int_{X_N}\abs{\nabla F}^2\abs{w_s}^2\diff x
   \leq\tfrac12\alpha^2\norm{w}^2 .
\end{equation}
The coefficient $1/2$ in \eqref{eq:form} fixes the critical constant.

\subsection{A uniform estimate}
Let $\gamma=e+\alpha^2/2$ and choose $\gamma<b<E_n$.
Combining \eqref{eq:agmon} with \eqref{eq:loc} gives
\begin{equation}\label{eq:uniform}
   (b-\gamma)\norm{w}^2
       \leq A\norm{P_Bw}^2
       \leq A\exp(2M_B)\norm{u}^2,
   \qquad M_B=\alpha\sup_{x\in B}\sqrt{1+\rho(x)^2}.
\end{equation}
For empty $B$ take $M_B=0$. On $B$ we used $F\leq\alpha r_\varepsilon$
and $\varepsilon\leq1$. Neither $B$ nor $A$ depends on $R,\varepsilon$.
Equation~\eqref{eq:coercive} then gives
$\norm{\nabla w}^2\leq4\abs{\gamma+Nm^2}\norm{w}^2$.
Thus \code{R2bUniform} controls both squared norms with a common
constant. The positive margin $b-\gamma$ explains the open interval
of rates.

\subsection{Removing both regularizations}
Take $R_l=l+1$ and $\varepsilon_l=1/R_l$. The phases converge to
$\alpha\rho$. Their partial derivatives converge to
$s_{ia}(x)=\alpha x_{ia}/\rho(x)$, with value zero at the origin.
The derivatives of the regularizations vanish there as well. For
$\alpha<0$ the appropriate phases are simply $\alpha r_{\varepsilon_l}$.
Their exponentials are bounded by one and their derivatives as phases
are bounded by $\abs{\alpha}$. In this case the integrability argument
does not square the one-sided hypothesis $\alpha<\alpha_c(e)$.

Choose representatives on the intersection of the countably many
sets of full measure used by the product rules. For $d_{ia,s}$
representing $\partial_{ia}u_s$, the two almost-everywhere limits are
\[
    v_s=\exp(\alpha\rho)u_s,\qquad
    g_{ia,s}=\exp(\alpha\rho)(d_{ia,s}+s_{ia}u_s).
\]
For nonnegative rates, Fatou's lemma and the uniform estimate give
$v_s,g_{ia,s}\in L^2$ component by component. For negative rates this
follows from boundedness of the weight and slope
(\code{R2bSequence}, \code{R2bFatou}).

It remains to identify $g_{ia,s}$ as a weak derivative. On the compact
support of a test $f$ the approximate exponentials have a common bound.
The derivative integrands are dominated by a constant times
$\abs{f}(\abs{d_{ia,s}}+\abs{\alpha}\abs{u_s})$, integrable by
Cauchy--Schwarz. The other side of \eqref{eq:weak} has the corresponding
majorant involving $\abs{\partial_{ia}f}\abs{u_s}$. Dominated convergence
therefore gives the weak identity. Permutation invariance and
\eqref{eq:dom} put $v$ in the form domain. Finally
\[
             \exp(\alpha\rho)d_{ia,s}=g_{ia,s}-s_{ia}v_s\in L^2 .
\]
Weak derivative uniqueness makes this true for every input representative.
The modules \code{R2bLimit} and \code{R2bAgmon} finish the proof of
Theorem~\ref{thm:agmon} and transport it to the original sites.

\section{Verification and adversarial checks}\label{sec:checks}

\subsection{Which statement reached the kernels?}
The build uses Lean~4.37.1 \cite{lean} and Mathlib \cite{mathlib} at
\code{58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}.
The certification reports record separate builds by the proof builder
and by a second model family. The latter assembled its own import closure
and started from empty project object directories. At each stage all
fresh objects agreed byte for byte with the builder's objects. The
final clean build compiled 90 modules without errors or warnings.

The release replay first copies just the two specification files into
a fresh directory and builds them with the package cache. It then
rebuilds the 90 modules, checks that the two specification objects agree
across builds and runs \code{leanexport} 3.1.0 on the two final roots.
For a check independent of project imports, the two kernels run with
\code{LEAN\_PATH} and \code{LEAN\_SRC\_PATH} unset.

The independent certification went further. It compared each canonical
proof export with a separate export of its statements. Structural
hashes agreed for all 35,041, 35,043 and 35,050 statement dependencies
respectively. For the final stage, the first 186,411,562 bytes matched
the isolated statement export, and the 22 selected definitions printed
by Nanoda were identical across the two files. The SHA-256 values of the
two specification sources, in the order \code{R1Spec}, \code{R2bSpec}, are
\hashline{2489d7eee9cb0782824c0de3c4b1f44f44ffc8371a7ff8225c953f1afd6af251}
\hashline{62d9206ef86bdd625205b3b92b49ed20834899b23022c4a59ebcd740a1f261a2}

\subsection{One byte stream per canonical replay}
Lean's default kernel, through \code{leanchecker -{}-from-export}, and
the independent Rust kernel \code{nanoda\_bin} 0.4.31 \cite{nanoda}
both returned status zero on each row. Their shared input comes from
one exporter. The two implementations do not independently reconstruct
the formal statement from the source text.

\medskip
{\small\noindent
\begin{tabularx}{\linewidth}{@{}Y r r r r@{}}
\toprule
Stage & Modules & Lines & Export bytes & Names \\
\midrule
Stage 1 & 61 & 6,897 & 377,494,798 & 53,503\\
Stage 2 & 80 & 8,454 & 381,922,620 & 53,859\\
Full + Agmon & 90 & 9,268 & 383,944,643 & 54,016\\
\bottomrule
\end{tabularx}\par}
\medskip
\noindent The ordered root pairs and SHA-256 digests are as follows.
\par\smallskip
\noindent\code{stage1\_flagship}, \code{stage1\_dom\_iff}
\hashline{0a2332e9af5acee34c58c788bdad62112fc4fcde3d16895c547d2e1ddec235bd}
\noindent\code{flagship\_full}, \code{flagship\_dom\_iff}
\hashline{73a2486d3813b4b9be9156007c320bd9232236f5b60470bc369be2ae5dcce084}
\noindent\code{flagship\_with\_agmon}, \code{flagship\_with\_agmon\_dom\_iff}
\hashline{81ebf4ec61bd9d0718129234500dd1e5a11fe77915d71daa96437218d6a2b783}
\smallskip

The second export contains \code{stage2\_hvz} through the proof of
\code{flagship\_full}. The third contains \code{agmon\_sharp\_h1}
through the final conjunction. Root order matters for byte comparison.
An extra three-root Stage~2 check passed both kernels. The report
traces differences in the strict structural comparison to binder
names and markers chosen when the exporter shared expressions.

The independent Python census parses JSON objects without relying on
key order. In the final file, 51,925 declaration records give 54,016
declared names after expanding inductive blocks. There are no unsafe
or partial records. Both root types are the expected proposition
constants. Only Lean's three standard axioms occur,
\code{[propext, Classical.choice, Quot.sound]}. Nanoda permits only that
list and sets \code{unpermitted\_axiom\_hard\_error} to true. This is
necessary because Lean's kernel checks proofs relative to the axioms
declared in the export.

\subsection{What the 50 controls tested}
Section~5 of each of the three bundled Fable reports records the
individual cases. The count below follows the certification convention.
It includes the three intentional acceptances in the Rider and excludes
auxiliary positive witnesses and refutations in the earlier stages.

\medskip
{\small\noindent
\begin{tabularx}{\linewidth}{@{}Y r r r r r@{}}
\toprule
Stage & Axioms & Terms & Changed claims & Expected passes & Total\\
\midrule
Stage 1 & 2 & 3 & 6 & 0 & 11\\
Stage 2 & 3 & 5 & 6 & 0 & 14\\
R2b-Sharp & 4 & 7 & 11 & 3 & 25\\
\midrule
Total & 9 & 15 & 23 & 3 & 50\\
\bottomrule
\end{tabularx}\par}
\medskip

\par\smallskip\noindent\textbf{Unauthorized assumptions.}
The two initial variants used a custom axiom or a proof placeholder.
Stage~2 added a genuine Stage~1 proof with the Stage~2 equality postulated as an axiom.
The Rider tested the two whole-result substitutions, a postulated
decay step and a placeholder after a genuine limit argument. The
census and Nanoda rejected all nine. Lean's checker alone accepted
the added assumptions.

\par\smallskip\noindent\textbf{Damaged proof terms.}
The three Stage~1 mutations changed the domain proof, the localization
proof and a conjunction component. The five Stage~2 mutations affected
the domain root, graph criterion, packet error, final conjunction and
reverse inclusion. The seven Rider mutations changed the domain root,
the conjunction, the weighted upper estimate, uniform bound, limiting
domain argument, one digit in the identity's proof pointer and the
public decay theorem. Both kernels rejected all fifteen.

\par\smallskip\noindent\textbf{Changed statements and positive controls.}
Stage~1 tried two removals of the charge-surplus hypothesis, removal of
positive total charge, an inapplicable dianion specialization, equality
from inclusion alone and a sign reversal. Stage~2 tested an open ray,
two wrong thresholds, omission of positive charge, reuse of Stage~1
alone and removal of the new imports. The Rider tried the closed endpoint
twice, an increased rate, two wrong electron counts, omission of the
gap, charge or eigen-equation, a different radius and two inadmissible
hydrogen rates. All 23 attempts failed.

The exact Rider statement, the hydrogen rate $99/100$ for $e=-1/2$
and a proof from the internal theorem omitting the gap hypothesis
all succeeded. This last case illustrates a limit of negative testing.
A failed use of a root does not refute the proposed statement. In Lean,
if $e\geq E_n$, the real square root of $2(E_n-e)$ is zero. Only negative
rates then satisfy the rate inequality, and their bounded weights
already suffice. The public theorem retains the physically relevant
subthreshold hypothesis.

\subsection{Reproduction and scope of trust}
Verify \code{SHA256SUMS} from the release root and run
\code{./lean/replay.sh} against a prepared, pinned package cache.
The command regenerates the final export and checks both roots.
It does not rerun the historical control suite. The original reports
preserve the circumstances of those checks, including references to
working logs outside this package. The mathematical identification of
the definitions in Section~\ref{sec:model} remains a task for the reader.

\subsection*{Assistance and review}
GPT-6.3 Astra, Claude Fable 5.2 and Gemini 4 Neon assisted this work in
T3 Code. The Fable reports document model-assisted independent rebuilds,
statement comparisons and control tests. Human peer review remains separate.

\appendix
\section{Source inventory}\label{sec:inventory}

The following list partitions the 90 local modules in the import
closure of \code{R2bAgmon}. Each name denotes a file in \code{lean/src}
with suffix \code{.lean}. The totals count physical lines, including
comments, imports and whitespace. No earlier numerical certificate is
an input to the three theorems. The two public specification files
are counted once, within Stage~1 and R2b-Sharp respectively.

\par\medskip\noindent\begin{minipage}{\linewidth}
\textbf{Unit-charge theory \quad 41 modules, 5,032 lines}\par\smallskip
\small\noindent
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\ttfamily\arraybackslash}X@{}}
\toprule
Spaces and estimates & Spec SpecChecks Hardy ManyBody Joint Shell FormBounds \\
Approximation and symmetry & Mollify Approximation Core Fermion Proper Density Recovery \\
Forms and operators & Domain Shifted ClosedForm Hamiltonian Variational Resolvent SpectralBottom Eigen Attainment \\
Compact localization & GradientTranslation ShiftAverage BallSamples LocalMap FiniteObservation RellichLocal \\
Exterior estimates & Slices SmoothPrice SlicePrice Partition WindowLoss Exterior DropGround \\
Attaching an electron & ReindexCost Wedge Packet Detached Escape \\
\bottomrule
\end{tabularx}
\end{minipage}\par

\par\medskip\noindent\begin{minipage}{\linewidth}
\textbf{Stage 1 \quad 20 modules, 1,865 lines}\par\smallskip
\small\noindent
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\ttfamily\arraybackslash}X@{}}
\toprule
Public definitions and transport & R1Spec R1Levels R1Bridge \\
Localization and eigenvectors & R1Keystone R1Complement R1Extraction R1Finite \\
Spectrum below the threshold & R1Inverse R1Discrete R1Essential \\
Ion cutoffs and remote trial states & R1Cutoff R1IMS R1Ion R1Attraction R1Attachment R1Binding \\
Separated subspaces and conclusion & R1Disjoint R1TrialSpan R1Infinite R1Stage1 \\
\bottomrule
\end{tabularx}
\end{minipage}\par

\par\medskip\noindent\begin{minipage}{\linewidth}
\textbf{Stage 2 \quad 19 modules, 1,557 lines}\par\smallskip
\small\noindent
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\ttfamily\arraybackslash}X@{}}
\toprule
Free wave packets & R1WeylCalculus R1WeylPhase R1WeylScale R1WeylPacket \\
Antisymmetry and pairing & R1WeylAttach R1WeylPair R1WeylForm R1WeylSlots R1WeylProduct \\
Slice estimates and form residual & R1WeylCauchy R1WeylIntegral R1WeylFubini R1WeylField R1WeylSlice R1WeylResidual \\
Singular sequences and conclusion & R1WeylEscape R1GraphLift R1WeylSequence R1Stage2 \\
\bottomrule
\end{tabularx}
\end{minipage}\par

\par\medskip\noindent\begin{minipage}{\linewidth}
\textbf{R2b-Sharp \quad 10 modules, 814 lines}\par\smallskip
\small\noindent
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\ttfamily\arraybackslash}X@{}}
\toprule
Statement and smooth weights & R2bSpec R2bRadius R2bWeight R2bMultiplier \\
Form identity and uniform control & R2bIdentity R2bUniform \\
Limit and conclusion & R2bSequence R2bFatou R2bLimit R2bAgmon \\
\bottomrule
\end{tabularx}
\end{minipage}\par
\medskip

The last three groups add 49 modules and 4,236 lines to the 5,032
companion lines, for 9,268 lines overall. The source and report hashes
are listed in \code{cert/MANIFEST.sha256}.

\end{document}